\documentclass[11pt]{article}
\usepackage[hmargin=1.2in,vmargin=1.05in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,graphicx}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\R}{\mathbb R}
\newcommand{\cl}{\operatorname{cl}}

\title{A convex neural code with no open polyhedral realization in any dimension}
\author{Ian D'Ambrosio\\Nth Research Collective}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We construct a finite neural code that has a bounded open convex realization in $\R^3$ but no open polyhedral realization in any finite dimension.
This answers a question of Kunin, Lienkaemper and Rosen (2023) and refutes their conjecture on codes below representable oriented matroids.
Six pairs of disjoint convex sets force linear dependencies among their separators.
We use these dependencies to force six central projections whose composition acts as an infinite-order rotation on a bounded planar section.
The section must be an open ellipse, which rules out polyhedrality.
An exact predicate generator specifies the code, and a separate checker verifies the finite data.
\end{abstract}

\section{Introduction}

For sets $U_1,\ldots,U_n$ in a real affine space $X$, their \emph{code} consists of the words
\[
   \{j:p\in U_j\}\qquad(p\in X).
\]
The code records exact membership, not just which intersections are nonempty.
In particular, the word $\varnothing$ records a point outside every set.
An \emph{open convex realization} uses open convex sets.
An \emph{open polyhedral realization} uses intersections of finitely many strict affine half-spaces.

\begin{theorem}\label{thm:main}
There is a finite family of bounded open convex sets in $\R^3$ whose code has no open polyhedral realization in any finite dimension.
\end{theorem}

Kunin, Lienkaemper and Rosen ask whether every open convex code can be realized with polytope interiors \cite[Question~6.3 in the arXiv version]{klr}.
Theorem~\ref{thm:main} answers this question negatively, even if the dimension of the polyhedral realization can increase.
This is the first possible dimension for the open convex realization: Bukh and Jeffs prove that bounded open convex planar realizations can be replaced by polygon interiors \cite[Theorem~1]{bj}.
A bounded realization on a line can also be thickened to one in the plane without changing its code.
Earlier examples distinguish open convexity from closed convexity \cite{lsw,cgik}.
Here the separation is between two classes of \emph{open} sets.

The construction replaces curved geometry by a condition on exact membership words.
Section~\ref{sec:pencil} shows how six pairs of labels force a pencil of separators, even when they do not cover both strict sides.
Section~\ref{sec:frame} uses pencils to force coordinates in a four-dimensional linear image of any homogenized realization.
In those coordinates, Section~\ref{sec:source} constructs six pairs of open convex sets that transfer a planar section through consecutive central projections.
Section~\ref{sec:obstruction} proves that the transferred section is an ellipse in every realization.
Section~\ref{sec:consequences} treats the oriented matroid conjecture and the bounded-domain convention.
Section~\ref{sec:replay} gives the exact replay for the finite construction data.

\section{Six pairs force a pencil}\label{sec:pencil}

Consider a pair of disjoint nonempty open convex sets, with labels $+$ and $-$.
A separating affine function is strictly positive on the first set and strictly negative on the second.
Strictness follows from openness and nonconstancy of the separating function.
The converse membership implications need not hold.
We use only that a point on the separator has neither label, a state denoted by $0$.

Six distinct lines through the origin in a plane give twelve strict sign words, called \emph{chambers}.
They also give twelve words with one zero, called \emph{rays}, and the all-zero word.
The signs flip in a fixed order around the circle, then repeat that order.
For example, use the forms $r,s,s-r,\ldots,s-4r$.
At $(s,r)=(1,0)$ the word is $(0,+,+,+,+,+)$.
The adjacent chambers differ only in the first sign.
We call this sign list the \emph{pencil sign list} for the six lines.

\begin{lemma}[Planar pencil]\label{lem:plane}
Suppose six pairs of disjoint open convex sets in an open convex planar domain have only words from a pencil sign list.
Suppose they realize all its chambers.
Then any six separators concur in the domain.
On each separator, the two short open segments starting from the common point carry the two prescribed ray words.
\end{lemma}

\begin{proof}
First we find the interval of all-zero words on each separator.
Then we show that the convex hull of these intervals is a point.
Write $L_i$ for the separator of pair $i$.
Join two chamber witnesses adjacent across a wall for pair $i$.
Their five common labels persist along the segment.
Its crossing with $L_i$ thus gives the corresponding ray word.
The opposite wall gives the opposite ray word.
Call the two points $Q_i^-$ and $Q_i^+$, in either order.

The two points lie on strictly opposite sides of each $L_j$ with $j\ne i$.
Thus each intersection $L_i\cap L_j$ exists and is strictly between both pairs of points.
It has at least two zeros, so its word is all zero.
On $[Q_i^-,Q_i^+]$, each ray word occurs on a relatively open interval at its own end.
This interval is convex because its five positive labels specify an intersection of convex sets.
The rest of the segment is a closed interval $I_i$ of all-zero words, which contains every crossing with another line.

Let $T$ be the convex hull of the endpoints of all $I_i$.
Suppose $T$ is not a point, and choose a vertex $v$ of $T$.
Let $J$ be the set of lines through $v$.
For each $i\in J$, the point $v$ is an endpoint of $I_i$.
For the lines other than the one that supplied $v$, this follows since their crossing with that line lies in $I_i$.
Extremality then rules out the relative interior of a nontrivial $I_i$.
If such an $I_i$ is a point, all six lines pass through $v$.

Assume instead that $|J|\le 3$.
On the source circle, mark the rays that approach the endpoint $v$ on the lines of $J$.
The signs outside $J$ agree on all the marked rays, since the corresponding separators are nonzero at $v$.
Those fixed strict signs cut out one angular interval of width less than $\pi$.
Only rays from $J$ lie inside it, and each has at most one ray there.
Hence the marked rays form a consecutive block bounded by rays from two distinct outside lines, say $L_j,L_k$.

Fix $i\in J$.
The two bounding rays have opposite signs for pair $i$.
They share a signed label from an outside index other than $j,k$ with the marked ray of $i$.
Let $U$ be the corresponding open convex set.
Then $v\in\cl U$.
Choose points of the bounding ray words arbitrarily close to their respective interval endpoints.
These endpoints are different from $v$, so a linear functional exposing $v$ on $T$ is strictly smaller at both chosen points.
Their segment crosses $L_i$ inside $U$ at a point $p$ with smaller functional value.
On $L_i$ this is the direction from $v$ into $I_i$.
Since $(v,p]\subseteq U$ by openness and convexity, nearby points of $I_i$ cannot have the all-zero word.
This contradiction shows that each vertex lies on at least four lines.
Two distinct vertices would share at least two of the six lines, which is impossible.
Thus $T$ is a point, and the intervals on either side give the two ray words of each line.
\end{proof}

\begin{lemma}[Ambient pencil]\label{lem:ambient}
Under the same conditions in an open convex domain of any finite affine dimension, the six affine separators span a two-dimensional space.
A two-plane meeting the domain witnesses the conclusion of Lemma~\ref{lem:plane}.
\end{lemma}

\begin{proof}
Number the chambers in cyclic order and take witnesses of chambers $0,4,8$.
The endpoints on each triangle edge share two labels, which persist along the edge.
The source sign list with those two labels consists of five consecutive chambers and the four rays between them.
This follows from the flip order: the other four lines flip once along that arc.
On the edge, each flipping label pair has a closed nonempty absence interval between the two strict signs.
The intervals cannot meet since that would give two zeros while the two fixed labels are present.
The strict words along the edge therefore trace all five chambers on the arc.

The triangle witnesses all twelve chambers.
Its vertices cannot be collinear: two affine functions on a line have at most three strict sign combinations, but two distinct pencil lines have four.
Apply Lemma~\ref{lem:plane} in the affine plane of the triangle.
The first two separating functions have independent linear parts on this plane.
Their common affine zero set $F_0$ has a direction space complementary to the plane's direction space.
Translate the three witnesses along any sufficiently small vector in the direction space of $F_0$.
Their labels persist by openness.
The same triangle argument puts the translated crossing on all six separators.
Thus the last four separators vanish on a relatively open subset of $F_0$.
An affine function vanishing there vanishes on $F_0$ and belongs to the span of the first two separators.
\end{proof}

\section{Forcing rational coordinates}\label{sec:frame}

Write $P=(x,y,z,w)^t$ for homogeneous coordinates.
A nonzero row $h$ defines two labels, given by $hP>0$ and $hP<0$, within an open convex domain in an affine chart.
We use the same two labels for proportional rows, with their order reversed for negative multiples.

\begin{lemma}[Calibrated coordinates]\label{lem:frame}
Given a finite list of nonzero rational rows in four coordinates, one can adjoin finitely many sign pairs with the following property.
In any open convex realization of the resulting sign conditions, the affine separators for the listed rows have the form
\[
              p\longmapsto \gamma_h hF(p,1),\qquad \gamma_h>0,
\]
where $F$ is a surjective linear map from the homogenized ambient space to $\R^4$.
One can use a chart $gP=1$ with $g$ positive on any prescribed compact set in $w=1$.
The source domain can be a bounded open cube containing the chart image of that compact set.
\end{lemma}

\begin{proof}
We use pencil signs to calibrate a basis, then force the listed rows by rational projective constructions.
View the rows as projective points, with their signs recorded separately.
For every required collinearity of three distinct points, complete the projective line to six distinct rational points.
These six rows evaluate on a common two-dimensional quotient.
Their only sign words are those of a pencil.
When all chambers occur, Lemma~\ref{lem:ambient} forces the corresponding separators to span a two-dimensional space.
Every pair is independent since its four strict sign combinations occur.
For any three of the rows, the rank-two relation excludes two opposite strict triples: the signs of its coefficients and their negatives.
All six other strict triples occur, so the separator relation excludes the same two.
This preserves the signs of the coefficients up to a common reversal.

Start with the four coordinate rows $e_i$, the six pair sums $e_i+e_j$, and the total sum $e_1+e_2+e_3+e_4$.
Require every pair sum on its defining line.
Require the total sum on the line of the two pair sums for each partition into pairs.
Fifteen of the sixteen strict basis orthants imply that the four basis separators are independent: a nonzero relation excludes at least two opposite orthants.
The relation signs for one partition express the total separator as a positive combination of the four basis separators.
Rescale the basis to make it their sum.
By the other partition relations, every pair-sum separator is a positive multiple of the sum of its two rescaled basis separators.

Use intersections of two distinct lines through earlier points to construct new projective points.
Both incidences force the new separator up to scale, since the two fixed lines have a unique intersection even in a larger projective space.
The relation signs fix its orientation.
Here is a construction of all rational projective points using these operations.
In the chart with $e_k$ as the origin, the other three basis points give the coordinate directions at infinity.
The pair sums with $e_k$ give axis unit points.
In a coordinate plane the line joining two unit points cuts the line at infinity in direction $(1,-1)$.
The corresponding pair sum at infinity gives direction $(1,1)$.
From $(a,0)$, move vertically to $(a,1)$ and project along either diagonal direction to the first axis.
This constructs $a-1$ and $a+1$.
Parallels construct $(n,m)$ from the two integer axis points.
For $m\ne0$, the line from the origin to $(n,m)$ meets the horizontal line at height $1$ at $(n/m,1)$.
Project vertically to obtain $n/m$ on the axis.
Combine two axis points by intersecting parallels.
To add a nonzero third coordinate $c$ to a nonzero planar point, use its line from the origin to find its direction at infinity.
Lift the planar point vertically to the parallel in that direction through the third axis point at $c$.
A zero planar point or a zero third coordinate needs no such step.
Changing $k$ covers all projective charts.
At each step, reuse a point if it has already been constructed.
Only finitely many steps are needed for the requested list.

After these steps, choose a rational row $g$ near $w$ outside the finitely many pencil spans and with nonzero basis coefficients.
Such choices exist because finitely many proper linear subspaces have empty interior.
Each pencil axis meets $gP=1$, and all its chambers occur near that axis.
The chart meets all strict basis orthants except the one in which every term of $gP$ is negative.
Take a bounded open cube large enough to contain these witnesses and the chart image of the prescribed compact set.
The rescaled basis separators, evaluated together, give $F$.
It is surjective by their independence.
\end{proof}

\section{The code in dimension three}\label{sec:source}

\subsection{A cycle of central projections}\label{sec:cycle}

In the chart $w=1$, use six planes $H_i=\{h_i=0\}$ with centers $b_i$ and projection points $a_i$.
Indices are cyclic modulo six.
Table~\ref{tab:projections} gives the data, with the last coordinate $1$ suppressed in the points.
Use the same $h_i$ for the linear form obtained by homogenizing the displayed equation.

\begin{table}[ht]
\centering
\begin{tabular}{clll}
\toprule
$i$ & $h_i$ at $w=1$ & $b_i$ & $a_i$ \\
\midrule
0 & $z$ & $(0,0,0)$ & $(0,0,2)$ \\
1 & $64x+y+z-1$ & $(0,0,1)$ & $(2,0,1)$ \\
2 & $x-1$ & $(1,0,1)$ & $(-1,0,-1)$ \\
3 & $z$ & $(0,0,0)$ & $(0,0,2)$ \\
4 & $-32x+64y+z-1$ & $(0,0,1)$ & $(0,2,1)$ \\
5 & $y-1$ & $(0,1,1)$ & $(0,-1,-1)$ \\
\bottomrule
\end{tabular}
\caption{The map from $H_i$ to $H_{i+1}$ takes $b_i$ to the midpoint of $[b_i,a_i]$.}
\label{tab:projections}
\end{table}

Let $B_i$ be the open coordinate box of radius $\delta=2^{-10}$ about $b_i$ in $w=1$.
In homogeneous coordinates define
\begin{equation}\label{eq:projection}
    T_iP=\frac12\left(P-a_i\frac{h_{i+1}(P)}{h_{i+1}(a_i)}\right).
\end{equation}
Its kernel is the line through $a_i$, which is off $H_i$ and $H_{i+1}$.
Thus $T_i$ is an isomorphism from $\ker h_i$ to $\ker h_{i+1}$.
The midpoint identity gives $T_i b_i=b_{i+1}$.
Throughout $B_i$, the value of $h_{i+1}$ has the sign opposite to its value at $a_i$.
Indeed the center values are opposite nonzero integers and the variation is at most $97\delta<1$.
Consequently the map sends a point of $B_i\cap H_i$ to the strict interior of its segment to $a_i$ after normalization to $w=1$.

On $\ker h_0$ use coordinates $(u,w)$, where $u=(x,y)^t$.
For clarity, the two three-step maps from $\ker h_0$ back to itself are
\begin{align*}
 (x,y,w)&\xrightarrow{T_2T_1T_0}(8x+y/8,\ y/8,\ w-161x/4-5y/8),\\
 (x,y,w)&\xrightarrow{T_5T_4T_3}(x/8,\ -4x+8y,\ w+20x-161y/4).
\end{align*}
These follow by substitution in \eqref{eq:projection}.
Their composition is
\begin{equation}\label{eq:return}
 (u,w)\longmapsto (Mu,w+cu),\qquad
 M=\begin{pmatrix}1&1/64\\-32&1/2\end{pmatrix},\qquad
 c=\begin{pmatrix}479/4&-101/32\end{pmatrix}.
\end{equation}
The coordinate $t=w+\ell u$, where $\ell=(1287/4,479/128)$, is invariant because $c+\ell M=\ell$.
In the section $t=1$, the return acts as $M$.
Direct multiplication gives
\begin{equation}\label{eq:metric}
 \det M=1,\quad \operatorname{tr}M=3/2,\quad M^tGM=G,
 \qquad G=\begin{pmatrix}64&1/2\\1/2&1/32\end{pmatrix}>I/64.
\end{equation}
The inequality follows from the leading minors of $G-I/64$.

\subsection{Open convex sets and membership implications}\label{sec:predicates}

Set $R=2^{-24}$ and write
\[
 J_0=\begin{pmatrix}1&0\\0&1\\0&0\\-\ell_1&-\ell_2\end{pmatrix},\qquad
 J_{i+1}=T_iJ_i,\qquad
 L_i=\{t b_i+J_i u:t>0,\ u^tGu<R^2t^2\}.
\]
The cone $L_i$ is relatively open and convex in $\ker h_i$.
The identities above give $T_iL_i=L_{i+1}$ and $L_6=L_0$.
The inequality $G>I/64$ gives $\|u\|_\infty<8Rt$ for its parameters.
Write $J_i[k]$ for row $k$ of $J_i$.
The recurrence gives the following bounds for $0\le i<6$:
\begin{align}
 8R\|J_i[4]\|_1 &\le 46895/268435456<1/2,\notag\\
 8R\|J_i[k]-b_i[k]J_i[4]\|_1 &\le 65/1048576<\delta/4\quad(1\le k\le3).
 \label{eq:small}
\end{align}
For $k_i\in L_i$ the first bound gives $w(k_i)>t/2$.
The second gives $\|k_i/w(k_i)-b_i\|_\infty<\delta/2$.

Choose $d_i$ as the first coordinate direction transverse to $H_i$, in the order $x,y,z$, with fourth coordinate zero.
Use two open convex sets defined by the following homogeneous predicates, restricted to the chart:
\begin{align}
 U_i &: P=k_i+\tau d_i,\quad k_i\in L_i,\quad |\tau|<\delta w(k_i)/4,\notag\\
 V_i &: P=k_i+\tau a_i,\quad k_i\in L_i,\quad 0<w(k_i)<2w(P).
 \label{eq:source-uv}
\end{align}
In each expression the decomposition is unique and linear in $P$: $L_i$ spans $\ker h_i$, and the fourth vector is transverse.
The predicates are thus strict linear tests and one strict quadratic test.
The parameter cones are convex, so these chart sets are open and convex.
In $w=1$, the set $U_i$ lies in $B_i$.
The set $V_i$ lies on rays from $a_i$ through $L_i\cap\{w=1\}$ with radial parameter $0<\lambda=w(k_i)<2$.
This bounds $V_i$ in $w=1$.

The source sets satisfy both implications
\begin{equation}\label{eq:relay}
 U_i\cap H_i\subseteq V_i,\qquad V_i\cap H_{i+1}\subseteq U_{i+1}.
\end{equation}
For the first, $P\in U_i\cap H_i$ has $\tau=0$ and $P=k_i$ with positive $w$.
For the second, $P\in V_i\cap H_{i+1}$ has $\tau=-h_{i+1}(k_i)/h_{i+1}(a_i)$.
Thus $P=2T_i k_i\in L_{i+1}$ and the transverse coordinate of $U_{i+1}$ is zero.

We add labels that force access to the projection points. At $a_i$ in $w=1$, use local affine coordinates $(s_i,r_i,q_i)$.
Take $b_i-a_i$ as the first basis vector and complete it with the two coordinate directions outside its first nonzero coordinate.
Use the homogeneous forms of these coordinates and put
\[
 W_i=\{P:w(P)>0,\quad |s_i(P)|,|r_i(P)|,|q_i(P)|<w(P)/4\}.
\]
In $W_i$ we have the implication
\begin{equation}\label{eq:trigger}
              q_i(P)=r_i(P)=0,\quad s_i(P)>0\quad\Longrightarrow\quad P\in V_i.
\end{equation}
In fact $P=s_i(P)b_i+(w(P)-s_i(P))a_i$.
The first summand belongs to $L_i$ and has $w$ coordinate $s_i(P)<w(P)/4$.
This gives the two strict tests for $V_i$.

Figure~\ref{fig:relay} indicates how these implications will transfer a section in an arbitrary realization.

\begin{figure}[ht]
\centering
\setlength{\unitlength}{1mm}
\begin{picture}(100,43)
\put(15,8){\rule{70mm}{0.4pt}}
\put(31,20){\rule{54mm}{0.4pt}}
\put(25,8){\rotatebox{45}{\rule{45.25mm}{0.4pt}}}
\put(25,8){\makebox(0,0){$\bullet$}}
\put(37,20){\makebox(0,0){$\bullet$}}
\put(57,40){\makebox(0,0){$\bullet$}}
\put(20,1){\makebox(10,5){$P$}}
\put(46,22){\makebox(16,5){$T_iP$}}
\put(60,37){\makebox(12,5){$a_i$}}
\put(86,6){\makebox(10,5)[l]{$H_i$}}
\put(86,18){\makebox(10,5)[l]{$H_{i+1}$}}
\end{picture}
\caption{A schematic in $w=1$. The point labeled $T_iP$ is normalized to $w=1$.
The first implication in \eqref{eq:relay} places $P$ in $V_i$.
The second sends the crossing with the target plane into $U_{i+1}$.}
\label{fig:relay}
\end{figure}

\subsection{The sign labels and the exact code}\label{sec:code}

Use Lemma~\ref{lem:frame} for the rows $w,h_i$, the six strict box bounds of each $B_i$, and the local rows
\begin{equation}\label{eq:localpencils}
           q_i,\qquad r_i,\ s_i,
           \ s_i-r_i,\ s_i-2r_i,\ s_i-3r_i,\ s_i-4r_i.
\end{equation}
Include every additional sign pair supplied by the lemma.
The last six rows in \eqref{eq:localpencils} are a pencil.
All its chambers occur in $W_i$ on both strict sides of $q_i=0$: choose the first two local coordinates in a chamber near their origin and choose either sign for the third.
Also $U_0$ has points on both strict sides of $h_0=0$, from small transverse displacements of $b_0$.

Take the compact set in Lemma~\ref{lem:frame} to contain the closures of $U_i,V_i,W_i$ and $B_i$ in $w=1$.
For example, the closed coordinate cube of radius $10$ contains them by the bounds above.
The chart map $P\mapsto P/g(P)$ preserves segments as sets where $g$ is positive.
Its inverse is normalization to $w=1$.
The images of the bounded open convex sets are thus bounded, open, and convex.
The code is realized by these 18 sets, the open chart cube $D$, and every sign pair restricted to $D$.
There is no label outside $D$, so the code contains $\varnothing$.
Within $D$, absence of both labels of a source pair is exactly the vanishing of its form.

For a fixed example, the generator in Section~\ref{sec:replay} gives 1,611 forms and thus 3,241 labels.
Its ordered predicates specify every codeword without enumerating the words.
If $\phi_j(P)$ is the predicate of label $j$, then the code is precisely
\begin{equation}\label{eq:word}
 \left\{\sigma\subseteq[3241]:\exists P\in\R^4,\quad
   g(P)=1,\quad \bigwedge_{j\in\sigma}\phi_j(P),\quad
   \bigwedge_{j\notin\sigma}\neg\phi_j(P)\right\}.
\end{equation}
The conditions in \eqref{eq:word} are rational polynomial tests over the reals, including tests on boundaries.

\section{Every realization has an elliptic section}\label{sec:obstruction}

In an arbitrary open convex realization, put primes on the sets and work inside $D'$.
All other labels imply the domain label.
Choose the calibrated coordinates from Lemma~\ref{lem:frame} and write $P(p)=F(p,1)$.
Every point of $U_i'$ has $w(P(p))>0$ and normalizes into $B_i$, since it carries all seven positive box and chart labels.
Every point of $W_i'$ also has $w(P(p))>0$.
For both implications in \eqref{eq:relay}, vanishing of the form implies absence of both labels of its pair.
Therefore they transfer as
\begin{align}
 p\in U_i',\ h_i(P(p))=0&\quad\Longrightarrow\quad p\in V_i',\notag\\
 p\in V_i',\ h_{i+1}(P(p))=0&\quad\Longrightarrow\quad p\in U_{i+1}'.
 \label{eq:transfer}
\end{align}

\begin{lemma}[Access to the projection point]\label{lem:apex}
For each $i$ there is a point $p_i\in W_i'\cap\cl V_i'$ such that $P(p_i)$ is a positive multiple of $a_i$.
\end{lemma}

\begin{proof}
Join the two witnesses in $W_i'$ for one chamber of the local pencil on opposite strict sides of $q_i=0$.
The segment crosses the separator $q_i(P(p))=0$ while preserving the chamber labels and $W_i'$.
Thus this relatively open slice of $W_i'$ witnesses all twelve chambers.
Lemmas~\ref{lem:ambient} and \ref{lem:plane} give a two-plane in the slice, with a crossing and a ray segment carrying $r_i=0,s_i>0$ as a sign word.
Along that segment the $q_i$ pair is absent, so the source implication \eqref{eq:trigger} puts the segment in $V_i'$.
Its endpoint $p_i$ is therefore in $\cl V_i'$ and has $s_i=r_i=q_i=0$ as separator equalities.
The endpoint also belongs to $W_i'$, so its $w$ coordinate is positive.
These conditions give the claimed positive multiple of $a_i$.
\end{proof}

For a set $A$ in the ambient affine coordinates, define the homogenized cone
\[
 C(A)=\{\lambda(p,1):p\in A,\ \lambda>0\},\qquad
 K_i=F(C(U_i'))\cap\ker h_i.
\]
The cone is open and convex when $A$ is open and convex.
We show that $T_i K_i\subseteq K_{i+1}$.
Take $P=F(X)\in K_i$ with $X\in C(U_i')$.
The first implication in \eqref{eq:transfer} puts $X$ in $C(V_i')$.
By Lemma~\ref{lem:apex}, there is $Y\in\cl C(V_i')$ with $F(Y)=a_i$, obtained by positive rescaling.
The box bound gives $\alpha=-h_{i+1}(P)/h_{i+1}(a_i)>0$.
The point $(X+\alpha Y)/2$ belongs to $C(V_i')$.
Indeed an open convex cone plus its closure lies in the cone: approximate the second summand by an interior point and absorb the small error into the first.
Its image is $T_iP$ and lies on $h_{i+1}=0$.
Apply the second implication in \eqref{eq:transfer} after normalizing in the lifted affine chart.
The point then belongs to $C(U_{i+1}')$, as required.

In $\ker h_0$, take the section of $K_0$ at $t=w+\ell u=1$ and write it as
\[
 S=\{u\in\R^2:(u,0,1-\ell u)^t\in K_0\}.
\]
The two witnesses on opposite strict sides of $h_0$ in $U_0'$ give a crossing by convexity.
At any such point, $w>0$ and $\|u/w\|_\infty<\delta$.
Hence $t/w\ge 1-\delta\|\ell\|_1>0$ and the section is nonempty.
The same bound gives $\|u\|_\infty\le\delta/(1-\delta\|\ell\|_1)$ throughout $S$.
The image under $F$ of the open cone $C(U_0')$ is open by surjectivity.
Thus $S$ is a bounded nonempty open convex planar set.
The six inclusions and \eqref{eq:return} give $MS\subseteq S$.

In coordinates making the form $G$ Euclidean, the matrix $M$ is a rotation by \eqref{eq:metric}.
It has infinite order: if $s_n=\operatorname{tr}(M^n)$, then $s_0=2$, $s_1=3/2$ and $s_{n+1}=(3/2)s_n-s_{n-1}$ by Cayley--Hamilton.
The integers $2^ns_n$ are odd for all $n\ge1$, by induction.
This excludes $M^n=I$.

The forward powers of an infinite-order planar rotation are dense among rotations.
Indeed among the first $N+1$ multiples of its angle, two lie within $2\pi/N$ modulo $2\pi$.
Their positive index difference gives a nonzero step of magnitude at most $2\pi/N$ in one direction.
Forward multiples of that step approximate every angle to that accuracy.
It follows that the closure of the transformed $S$ contains the full circle through a point of maximum norm.
This norm is positive since $S$ is nonempty and open.
By convexity and the choice of maximum, the closure is exactly the corresponding disk.
An open convex set is the interior of its closure by separation.
Consequently $S$ is an open ellipse.

If $U_0'$ were an open polyhedron, then $C(U_0')$ would be given by finitely many strict linear inequalities, including positivity of the last coordinate.
Its linear image is also an open polyhedron.
To see this, use coordinates for a projection and eliminate variables one at a time.
Keep constraints independent of the eliminated variable and compare each strict lower bound with each strict upper bound.
If either class of bounds is empty, no comparison is needed.
The section $S$ would then have its boundary in finitely many lines, incompatible with an ellipse of positive radius.
This proves Theorem~\ref{thm:main}.

\section{The two consequences}\label{sec:consequences}

\paragraph{Bounding domain.}
If a realization uses a bounding open polyhedron, intersect all neurons with that domain.
The empty word already occurs in our code, so evaluating outside the domain adds no word.
If a closed bounding polytope is used, restrict to its relative interior in its affine hull.
This restriction can lose exact words, but it preserves the hypotheses of the obstruction proof.
Indeed every universal membership condition survives restriction.
Every required witness asks only for the presence of specific labels: the pencil chambers, basis orthants, local chambers on either side of $q_i=0$, and the two sides of $h_0$ in $U_0$.
Each specified intersection of open neurons meets the relative interior by density.
The restricted sets are still open polyhedra in the affine hull if the neurons are polytope interiors.
This proves the negative answer to \cite[Question~6.3]{klr} in either convention.

\paragraph{Representable oriented matroids.}
The positive parts of covectors of a real vector configuration are exactly the words of its strict linear half-spaces.
The zero vector supplies the empty word.
Taking a trunk restricts the domain to the intersection of a specified collection of neurons.
For a code morphism, the inverse image of a single-label trunk is a trunk, possibly empty.
Thus an output neuron is an intersection of input neurons, or is empty, in the current domain.
Both operations preserve open polyhedrality in the domain.
This remains true for trunks that are empty or equal to the entire code, and does not depend on surjectivity of a morphism.
Any code below a representable positive covector code that contains $\varnothing$ therefore has an ambient open polyhedral realization.
Intersect each neuron with the final domain and use $\varnothing$ outside it.
Our code cannot lie below any such code.
This refutes the conjecture following Question~6.3 of \cite{klr}, and the minor formulation of Trang and Jeffs \cite[Conjecture~3]{jt}.

\section{Exact specification and replay}\label{sec:replay}

The companion Python files use only the standard library.
Run the generator in the replay directory to export the predicates and incidence certificate:
\begin{verbatim}
python3 generate_code.py
\end{verbatim}
The verifier reads this export on standard input.
It does not import the generator.
The export orders primitive integer forms with positive first nonzero coefficient lexicographically.
Each record of a new intersection gives its four earlier defining points and is checked against two distinct incident lines.
The two lines each have a six-form pencil that contains the required triple.
The replay checks 393 ordered intersections and 795 pencil records, counted with repetitions.

For these forms, the largest absolute coefficient is $L=3075$.
With $N=100+6L^3$, the chart row is $g=w+x/N+y/N^2+z/N^3$.
Use the open cube $|x|,|y|,|z|<10(L+1)^2N^3$ on $g=1$.
To see that $g$ avoids the pencil spans, extend two independent pencil rows by a coordinate row to three independent rows.
The vector of signed maximal minors is nonzero with integer entries of magnitude at most $6L^3$.
If $g$ annihilated this vector, reduction modulo $N$ in the equation for $N^3g$ would force each entry to vanish.
For any pencil axis, solve its two row equations and $g(P)=1$ using a nonsingular three-column minor.
Cramer's rule bounds the coordinates by $2L^2N^3$ after one coordinate is set to zero.
This puts the axis inside the cube, with all chambers nearby.
For a feasible strict basis orthant, set the terms of $g$ to its prescribed signs at magnitude $1/8$.
Increase one of its positive terms until the sum is $1$.
This puts every coordinate in magnitude at most $2N^3$.
The compact cube of radius $10$ in $w=1$ has $g>1/2$ and maps inside the chosen domain.

The checker constructs rational witnesses for the strict chamber and orthant conditions.
It verifies the cyclic sign conditions of Section~\ref{sec:pencil} and the rank-two conditions that exclude other pencil words.
It verifies the six smallness bounds \eqref{eq:small} and the projection identities in Sections~\ref{sec:cycle} and \ref{sec:predicates}.
It pulls the exported linear and quadratic predicates back to the coordinates in \eqref{eq:source-uv} and the local coordinates of the boxes.
These are polynomial identities, so the checks of the box, relay and apex implications apply at every real point.
The checker also verifies the local chamber witnesses and the two sides of the initial cut.
It rejects changes to a box, relay, disk or incidence-order record.
This replay does not enumerate the words of \eqref{eq:word} or use rational sampling to infer their absence.

\section*{Research system disclosure}
Nth Research Collective operates the research system Beyond.
Beyond provided material assistance with the construction, proof, replay code, and manuscript.
The author takes responsibility for the work.


\begin{thebibliography}{9}
\bibitem{bj} B. Bukh and R. A. Jeffs.
\newblock Planar convex codes are decidable.
\newblock \emph{SIAM J. Discrete Math.}, 37(2):951--963, 2023.
\newblock \href{https://arxiv.org/abs/2207.06290}{arXiv:2207.06290}, \href{https://doi.org/10.1137/22M1511187}{doi:10.1137/22M1511187}.

\bibitem{cgik} J. Cruz, C. Giusti, V. Itskov, and B. Kronholm.
\newblock On open and closed convex codes.
\newblock \emph{Discrete Comput. Geom.}, 61:247--270, 2019.
\newblock \href{https://arxiv.org/abs/1609.03502}{arXiv:1609.03502}.

\bibitem{jt} T.-T. Trang and R. A. Jeffs.
\newblock Covering relations in the poset of combinatorial neural codes.
\newblock In \emph{Proceedings of the 4th (2025) and 3rd (2024) NeurIPS Workshops on Symmetry and Geometry in Neural Representations}, PMLR 282:225--242, 2026.
\newblock \href{https://proceedings.mlr.press/v282/trang26a.html}{Proceedings}, \href{https://arxiv.org/abs/2512.04241}{arXiv:2512.04241}.

\bibitem{klr} A. B. Kunin, C. Lienkaemper, and Z. Rosen.
\newblock Oriented matroids and combinatorial neural codes.
\newblock \emph{Combinatorial Theory}, 3(1):14, 2023.
\newblock \href{https://arxiv.org/abs/2002.03542v2}{arXiv:2002.03542v2}, \href{https://doi.org/10.5070/C63160427}{doi:10.5070/C63160427}.

\bibitem{lsw} C. Lienkaemper, A. Shiu, and Z. Woodstock.
\newblock Obstructions to convexity in neural codes.
\newblock \emph{Adv. in Appl. Math.}, 85:31--59, 2017.
\newblock \href{https://arxiv.org/abs/1509.03328}{arXiv:1509.03328}.
\end{thebibliography}
\end{document}